\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,top=28mm,bottom=28mm,left=31mm,right=31mm,headsep=12pt]{geometry}
\usepackage{tikz,booktabs}
\definecolor{sea}{RGB}{0,85,87}
\definecolor{rust}{RGB}{166,65,26}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Four circular shadows and a sharp volume bound},
 pdfauthor={Yuji Onoda},pdfsubject={Convex bodies with rotationally symmetric planar projections},
 pdfkeywords={convex body, constant width, orthogonal projections, volume inequality}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\E}{\mathbb E}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\ii}{\mathrm i}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Dset}{\mathcal D}
\newcommand{\convclass}{\mathcal C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\begin{document}
\title[Four circular shadows and a sharp volume bound]{Four circular shadows and a sharp volume bound}
\author{Yuji Onoda}
\date{16 December 2026}
\subjclass[2020]{Primary 52A15. Secondary 52A20, 52A38, 52A40}
\keywords{Convex body, orthogonal projection, rotational symmetry, constant width, volume inequality}
\begin{abstract}
Suppose that every planar orthogonal projection of a convex body in three
dimensions has a rotational symmetry of order at least three. Both the order
and the centre may depend on the plane. Unless the body is a ball, exactly
one, two or three unoriented directions give disks, and any such set of
directions can be prescribed. All these bodies have constant width. Their
volume is at least $197/224$ of that of the ball of the same width, with a
unique minimiser up to similarity. We give a sharp linear refinement in
terms of the angles between the disk directions. For nonballs in this class we further show that the volume ratios at the limit
of inward normal displacement fill $[197/224,53/56]$. This range is
attained at a fixed reduced denominator, giving counterexamples to a
conjecture of Guilfoyle and Klingenberg.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

A ball casts a circular shadow in every direction. How many circular
shadows certify that a body is a ball if each shadow admits a rotation
of order at least three? We count opposite viewing directions only
once, and we use parallel light throughout.

A convex body is a compact convex set with nonempty interior. Write
$K|P$ for its orthogonal projection onto a linear two-plane $P$. For
$d\ge 3$ let $\convclass_d$ consist of the convex bodies in $\R^d$ for which
each $K|P$ is invariant under a rotation through $2\pi/q(P)$ about some
point of $P$, with $q(P)$ an integer at least three. No common centre
or common order is assumed. In $\R^3$ write $[n]=\{n,-n\}$ for the axis
of a unit vector $n$ and put
\[
 \Dset(K)=\{[n]:K|n^\perp\text{ is a disk}\}.
\]
An axis here need not be an axis of symmetry of $K$.

\begin{theorem}[The fourth circular shadow]\label{thm:four}
If $K\in\convclass_3$ is not a ball, then $1\le|\Dset(K)|\le3$.
Every set of one, two or three distinct axes occurs as the entire set
$\Dset(K)$ of such a body. In particular, four distinct disk axes force
a ball, and three do not.
\end{theorem}

Every $K\in\convclass_d$ has constant width, as proved below.
For $K\in\convclass_3$ denote by $B_K$ a ball of this width and put
$I(K)=\vol(K)/\vol(B_K)$. The support function is
$h_K(u)=\max_{x\in K} x\cdot u$ for $\norm{u}=1$.

\begin{theorem}[Minimum volume]\label{thm:min}
For every $K\in\convclass_3$,
\[
 I(K)\ \ge\ \frac{197}{224}.
\]
Equality holds precisely for the images under similarities of the body
with support function
\begin{equation}\label{eq:ext}
 h_*(u)=1+\frac{3\sqrt6}{8}\,u_1u_2u_3,\qquad u\in\Sph^2 .
\end{equation}
\end{theorem}

The three coordinate axes give the circular shadows of the minimiser.
Figure~\ref{fig:shadows} illustrates what happens when the viewing
direction moves away from one of them. The variation in the area of
these shadows will be the link between the two theorems.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.29cm,y=1.29cm]
 \foreach \pos/\amp/\lbl in {0/0/{(0,0,1)},3.55/{17*sqrt(6)/576}/{(1,1,4)},7.1/{1/8}/{(1,1,1)}} {
  \begin{scope}[shift={(\pos,0)}]
   \pgfmathsetmacro{\bb}{\amp}
   \path[fill=sea!7,draw=sea,line width=0.9pt,line join=round]
   plot[domain=0:360,samples=181,variable=\t]
   ({cos(\t)-\bb*cos(4*\t)+2*\bb*cos(2*\t)},
    {sin(\t)-\bb*sin(4*\t)-2*\bb*sin(2*\t)}) -- cycle;
   \ifdim\bb pt>0pt
    \draw[rust,densely dashed,thin] (0,0) circle[radius=1];
   \fi
   \fill[sea] (0,0) circle[radius=0.95pt];
   \node[font=\small] at (0,-1.37) {$\lbl$};
  \end{scope}
 }
\end{tikzpicture}
\caption{Three shadows of the minimiser, drawn to the same scale after
planar rigid motions. Labels give unnormalised viewing vectors.
Dashed circles have radius one. The curves are plotted from \eqref{eq:amplitude}
using the boundary parametrisation in Section~\ref{sec:volume}.}\label{fig:shadows}
\end{figure}

\subsection*{Relation to previous work}
Myroshnychenko, Ryabogin and Saroglou
\cite[Theorems 1.2 and 5.4]{MRS} proved that requiring $q(P)\ge4$
on every plane forces a ball. For order three they exhibited
$1+\varepsilon u_1u_2u_3$ for small $\varepsilon$.
Their threshold concerns the order of a rotation. The threshold in
Theorem~\ref{thm:four} counts exceptional planes. The general product
of three linear forms already appears in Bryant's construction
\cite{Bryant} and in \cite[\S8.5]{MMO}. We prove that these products
exhaust the three-dimensional class up to translations and changes of
scale, and determine the precise range of the coefficient.

Our proof uses the frame differentiation identities of Fang
\cite[(9) and the proof of Lemma 3.1]{Fang}. A nonzero Fourier
coefficient of order $m\ge4$ forces the two coefficients of orders
$m-2$ and $m+2$ to vanish on an open set of frames. This observation
allows the rotation order to vary. The resulting cubic can be factored
modulo a linear term by the classical Maxwell--Sylvester theorem
\cite[Theorem 1]{KW}. The zeros of its highest circle mode also have
a multipole interpretation \cite[(82)]{Bruno}.

Guilfoyle and Klingenberg \cite[\S4.3, Figure 5]{GK} obtained a volume
ratio of approximately $0.879464$ numerically for a tetrahedrally
symmetric example. Section~\ref{sec:end} relates that construction
to \eqref{eq:ext}. Theorem~\ref{thm:min} proves optimality in the full
projection class. The projection hypothesis matters even among bodies
with tetrahedral symmetry. Arman, Bondarenko, Prymak and Radchenko
\cite[Theorems 1.1 and 1.2]{ABPR} constructed a constant-width body
with that symmetry and ratio $0.802970255\ldots$.

\section{From planar rotational symmetry to a cubic}\label{sec:modes}

We use two facts about support functions. Restriction to the unit circle
of $P$ gives the support function of $K|P$, and translation adds a linear
function. On a circle the latter changes only the modes $\pm1$.

\begin{lemma}[Neighbouring modes]\label{lem:mode}
Let $h$ be continuous and real on $\Sph^2$. For a positively oriented
orthonormal frame $R=(x,y,n)$ write
\[
 u_R(t)=x\cos t+y\sin t,\qquad
 h_m(R)=\frac1{2\pi}\int_0^{2\pi}h(u_R(t))e^{-\ii mt}\dd t .
\]
If $m\ne0$ and $h_{m-2}$ and $h_{m+2}$ both vanish on an open
subset of $\SO(3)$, then $h_m$ vanishes there as well.
\end{lemma}

\begin{proof}
We recall the calculation in \cite[(9)]{Fang}. Put
$J_jv=e_j\times v$ for the standard basis vectors $e_j$, and write
$X_j$ for differentiation along $R\exp(sJ_j)$ at $s=0$. Let
$X_\pm=X_1\pm\ii X_2$. The variations of $u_R(t)$ are $n\sin t$,
$-n\cos t$ and $u'_R(t)$, in that order. For smooth $h$, differentiation
under the integral and integration by parts give
\begin{equation}\label{eq:shifts}
 X_+ h_m=-X_- h_{m-2},\qquad
 X_- h_m=-X_+ h_{m+2},\qquad X_3h_m=\ii m h_m .
\end{equation}
The mode shifts follow from $\sin t\mp\ii\cos t=\mp\ii e^{\pm\ii t}$.
The vector fields satisfy $[X_1,X_2]=X_3$ by the matrix identity
$[J_1,J_2]=J_3$.

For continuous $h$, approximate uniformly by restrictions of
polynomials. The coefficients converge uniformly on the frame group,
so \eqref{eq:shifts} holds in distributions by testing against smooth
functions. On the given open set both $X_1h_m$ and $X_2h_m$ vanish.
Their commutator gives $\ii m h_m=0$ there in distributions, hence
pointwise by continuity.
\end{proof}

\begin{proposition}[Cubic characterisation]\label{prop:cubic}
For $d\ge3$, a convex body $K$ belongs to $\convclass_d$ if and only if
\begin{equation}\label{eq:cubic}
 h_K(u)=w+P(u),\qquad u\in\Sph^{d-1},
\end{equation}
where $w>0$ and $P$ is a real homogeneous cubic, possibly zero.
In this case the width is $2w$, and every planar projection has
threefold rotational symmetry.
\end{proposition}

\begin{proof}
First take $d=3$ and $h=h_K$. For every frame $R$ and every $m\ge2$,
a nonzero $h_m(R)$ requires $q(P)\mid m$, where $P$ is spanned by
the first two frame vectors. Indeed one can first translate the centre
of rotation to the origin and then shift $t$ by $2\pi/q(P)$.
In particular $h_2=0$. Fix $m\ge4$ and consider the open set
$U_m=\{R:h_m(R)\ne0\}$. At each of its frames the order $q(P)$
divides $m$ and cannot divide either $m-2$ or $m+2$, as $q(P)\ge3$.
Both indices are at least two. Hence $h_{m-2}=h_{m+2}=0$ on $U_m$.
Lemma~\ref{lem:mode} forces $U_m$ to be empty.

Thus on each circle only the modes $0,\pm1,\pm3$ occur, by reality
and uniqueness of Fourier coefficients. In higher dimensions the same
conclusion follows by considering every three-dimensional linear
subspace. The even part $(h(u)+h(-u))/2$ is constant on every great
circle and therefore constant globally, since any two directions lie
on such a circle. Denote this constant by $w$. Nonempty interior gives
$w>0$.

Define $P(0)=0$ and $P(X)=\norm{X}^3(h(X/\norm{X})-w)$ for $X\ne0$.
Its restriction to each two-plane is a homogeneous cubic. In plane
coordinates $(s,t)$ the positive modes give $(s+\ii t)(s^2+t^2)$
and $(s+\ii t)^3$, and the negative modes give their conjugates.
Every affine line lies in some linear two-plane. Thus $P$ has degree
at most three along every coordinate line. Interpolating successively
at $0,1,2,3$ in each coordinate expresses $P$ as a polynomial on
$\R^d$ (compare \cite[\S6.2]{Fang}). The identity $P(rX)=r^3P(X)$
for $r>0$ leaves only terms of total degree three.

Conversely, the restriction of \eqref{eq:cubic} to a great circle has
just the allowed modes. Translating away the first harmonic leaves
a $2\pi/3$-periodic support function. This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:half}
If every planar projection of a convex body in $\R^d$, $d\ge3$, admits
a nonidentity rotation, the body is centrally symmetric or belongs to
$\convclass_d$.
\end{corollary}

\begin{proof}
If the rotation angle is an irrational multiple of $2\pi$, the
projection is a disk by continuity. Hence each plane admits a finite
order $q\ge2$. For odd $m\ge5$, an
order dividing $m$ must be odd and at least three. The preceding
argument eliminates all such modes. The odd part of $h_K$ therefore
agrees on the sphere with a homogeneous cubic $P$ by the same
interpolation. Its third coefficient on an orthonormal pair $(x,y)$ is
$P(x-\ii y)/8$, using the polynomial extension to complex arguments.
If it vanishes identically, the odd part is linear on every circle.
Its degree-one homogeneous extension is additive on every two-plane
and thus linear globally. Removing that linear term leaves an even
support function, so $K$ is centrally symmetric.

Otherwise this coefficient is nonzero on a dense set of frames by
real analyticity on the connected group $\SO(d)$. On those frames
$q=3$. All coefficients of orders $m\ge2$ not divisible by three
therefore vanish everywhere by continuity. Removing the first harmonic
on each circle gives threefold symmetry.
\end{proof}

\newpage
\section{The three axes and the convexity threshold}\label{sec:axes}

From now on $d=3$. We first normalise the width to two.
By the real Maxwell--Sylvester factorisation \cite[Theorem 1]{KW},
a homogeneous cubic is a product of three real linear forms plus
$\norm{u}^2$ times a linear form, with a scalar coefficient allowed
on the product. On the sphere the last summand is a translation.
Proposition~\ref{prop:cubic} therefore gives, up to translation,
\begin{equation}\label{eq:prod}
 h(u)=1+\lambda(a\cdot u)(b\cdot u)(c\cdot u),\qquad
 a,b,c\in\Sph^2 .
\end{equation}
For a nonball the product has nonzero coefficient and its three axes
are unique as an unordered multiset, by the uniqueness in the
factorisation theorem. Repetitions are allowed. With
$(a_1,a_2,a_3)=(a,b,c)$ define
\begin{equation}\label{eq:F}
 F(n)=\prod_{j=1}^3\bigl(1-(a_j\cdot n)^2\bigr),\qquad
 M=\max_{n\in\Sph^2}F(n).
\end{equation}
In particular $0<M\le1$.

\begin{proposition}\label{prop:admiss}
The function \eqref{eq:prod} is a support function if and only if
$4\lambda^2 M\le1$. For each unit $n$, after a translation and a
rotation of the plane, the support function of the projection is
\begin{equation}\label{eq:amplitude}
 H_n(t)=1+B(n)\cos(3t),\qquad B(n)=\frac{|\lambda|}{4}\sqrt{F(n)} .
\end{equation}
\end{proposition}

\begin{proof}
In the frame $(x,y,n)$ the coefficient at frequency three of the
restricted product term equals
$\lambda\prod_j(a_j\cdot(x-\ii y))/8$. Its modulus is $B(n)/2$,
since $\abs{a_j\cdot(x-\ii y)}^2=1-(a_j\cdot n)^2$.
Only frequency one remains besides the constant and the third
harmonic, which proves \eqref{eq:amplitude} after recentering and
choosing the angular origin.

For completeness, a $C^2$ function on the sphere is a support function
if and only if every great-circle restriction $H$ satisfies $H+H''\ge0$.
Necessity follows by taking a support point at $t$ and testing it at
$t\pm s$, giving $H(t+s)+H(t-s)\ge 2H(t)\cos s$. For sufficiency take
$p=h(u)u+\nabla_{\Sph^2}h(u)$ and a unit-speed great-circle arc
$\gamma$ from $u$ to $v$, of length $\ell\le\pi$. Set $H=h\circ\gamma$.
The function $H-p\cdot\gamma$ has both initial data zero, whence
\[
 h(v)-p\cdot v=\int_0^\ell (H+H'')(t)\sin(\ell-t)\dd t\ \ge\ 0 .
\]
Thus $p$ lies in every defining half-space and attains the support
value at $u$. Their intersection is bounded, and in our case width two
ensures nonempty interior. First harmonics cancel in $H+H''$, so the
test is $1-8B(n)\cos(3t)\ge0$ for all $t,n$. This is equivalent to
the claimed bound, including equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
For $\lambda\ne0$, the projected body is a disk precisely when
$F(n)=0$, since translation cannot remove the third harmonic. Thus
\begin{equation}\label{eq:disks}
 \Dset(K)=\{[a],[b],[c]\}.
\end{equation}
Conversely, choose unit representatives of the prescribed axes,
repeating one as needed to obtain three vectors. Any
$0<|\lambda|<1/2$ meets the convexity test and gives exactly the desired
set by \eqref{eq:disks}. Off these axes the third coefficient
is nonzero, so each remaining shadow has rotational symmetry group
of order exactly three.
\end{proof}

\subsection*{The orthogonal example}
For an orthonormal triple the factors of $F$ sum to two. The
arithmetic--geometric mean inequality gives $M=8/27$, attained at
$|n_i|=1/\sqrt3$. The exact threshold for $1+\lambda u_1u_2u_3$
is consequently $|\lambda|\le3\sqrt6/8$. This corrects the larger
range stated for this example in \cite{Bryant} and \cite[\S8.5]{MMO}.
It can also be checked directly. On the great circle spanned by
$v=(2,-1,-1)/\sqrt6$ and $w=(0,1,-1)/\sqrt2$, the product of the three
coordinates of $v\cos t+w\sin t$ is $\cos(3t)/(3\sqrt6)$. For
$\lambda>3\sqrt6/8$ this gives $H(0)+H''(0)<0$.

\section{Recovering volume from shadows}\label{sec:volume}

Let $\E$ denote expectation for a uniformly distributed $n\in\Sph^2$.
The same function $F$ that determines the circular shadows controls
the loss of volume from the ball. Write
\begin{equation}\label{eq:inv}
 \begin{gathered}
 x=a\cdot b,\qquad y=b\cdot c,\qquad z=c\cdot a,\\
 S=x^2+y^2+z^2,\qquad p=xyz,\qquad T=5+3S-2p .
 \end{gathered}
\end{equation}
These last three quantities are unchanged by reversing any axis.

\begin{lemma}\label{lem:volume}
For the body in \eqref{eq:prod},
\begin{equation}\label{eq:vol}
 I(K)=1-\frac{3\lambda^2}{4}\E F
     =1-\frac{\lambda^2}{35}T .
\end{equation}
\end{lemma}

\begin{proof}
A planar support function $H$ with $H+H''>0$ parametrises its
boundary by $H(t)e(t)+H'(t)e'(t)$, where $e(t)=(\cos t,\sin t)$.
The signed area integral and \eqref{eq:amplitude} give
\[
 \area(K|n^\perp)=\frac12\int_0^{2\pi}H_n(H_n+H_n'')\dd t
   =\pi(1-4B(n)^2)=\pi\left(1-\frac{\lambda^2}4 F(n)\right).
\]
The formula extends to the endpoint by replacing $\lambda$ with
$r\lambda$ and taking $r\uparrow1$, since uniform convergence of
support functions implies Hausdorff convergence and area is continuous.
Cauchy's projection formula \cite[Theorem 1]{TV} gives the surface
area $A(K)=4\E\,\area(K|n^\perp)$. Blaschke's identity for width two
\cite[Corollary 1]{AG} gives $\vol(K)=A(K)-8\pi/3$. Dividing by
$4\pi/3$ yields the first expression in \eqref{eq:vol}.

To compute the mean, put $U_j=a_j\cdot n$. For any $v$ we have
$\E(v\cdot n)^{2k}=\norm{v}^{2k}/(2k+1)$, since one coordinate of $n$
is uniform on $[-1,1]$. Comparing coefficients for
$v=\sum_j t_j a_j$ gives
\[
 \E U_j^2=\frac13,\qquad
 \E U_i^2 U_j^2=\frac{1+2(a_i\cdot a_j)^2}{15}\quad(i\ne j),\qquad
 \E U_1^2 U_2^2 U_3^2=\frac{1+2S+8p}{105}.
\]
Thus $\E F=(3+2S)/15-(1+2S+8p)/105=4T/105$.
\end{proof}

\section{A sharp bound in terms of the angles}\label{sec:sharp}

For a nonball put $\delta=\max\{|x|,|y|,|z|\}$. Equivalently,
$\delta$ is the largest absolute inner product between two distinct
disk axes when there are three, and is one if an axis is repeated.
Thus $\delta$ depends only on the observed set of circular shadows.

\begin{theorem}[Sharp linear refinement]\label{thm:linear}
Every nonball $K\in\convclass_3$ satisfies
\begin{equation}\label{eq:lin}
 I(K)\ \ge\ \frac{197}{224}+\frac{39}{1120}\,\delta .
\end{equation}
Up to similarity the equality cases are \eqref{eq:ext} and the body
with support function $1+u_3^3/2$. The coefficient of $\delta$ is
best possible for this constant term.
\end{theorem}

\begin{proof}
We first show
\begin{equation}\label{eq:mlow}
 M\ge
 \begin{cases}
  8/(27(1-\delta)), & 0\le\delta\le 1/3,\\[2pt]
  (1+\delta)^2/4, & 1/3\le\delta\le1 .
 \end{cases}
\end{equation}
Reorder the vectors and choose signs so $a\cdot b=\delta$.
If $\delta=1$, a common perpendicular to $a,b,c$ gives $M=1$.
Otherwise work in the plane $E=(a+b)^\perp$ and set
$e=(a-b)/\norm{a-b}$, $k=(1-\delta)/2$. For every unit $n\in E$,
\[
 (a\cdot n)^2=(b\cdot n)^2=k(e\cdot n)^2 .
\]
For any $t\in[0,1]$ we can choose such an $n$ with
$(e\cdot n)^2\le t$ and $(c\cdot n)^2\le1-t$.
Indeed, in $E$ choose unit vectors $v\perp e$ and $w\perp c$,
with signs giving an angle of at most $\pi/2$. On the shorter arc
from $v$ to $w$ choose $n$ at angular distances at most
$\arcsin\sqrt t$ and $\arcsin\sqrt{1-t}$ from the respective
endpoints. This is possible because the two bounds sum to $\pi/2$.
The desired dot product estimates follow by taking sines.
Consequently $M\ge t(1-kt)^2$. Substituting
$t=\min\{1,1/(3k)\}$ proves \eqref{eq:mlow}.

We next prove
\begin{equation}\label{eq:key}
 \frac{8T}{M}\le135-39\delta .
\end{equation}
We have $S\le3\delta^2$ and $|p|\le\delta^3$. The Gram matrix
$G=(a_i\cdot a_j)_{i,j=1}^3$ has $\det G=1-S+2p\ge0$. Hence
\[
 T\le5+11\delta^2,\qquad T\le6+2S\le6+6\delta^2 .
\]
For $0\le\delta\le1/3$, use the first bounds on $M$ and $T$. The
difference between the right and left sides of \eqref{eq:key} is at least
\[
 135-39\delta-27(1-\delta)(5+11\delta^2)
   =\delta\bigl(96-297\delta(1-\delta)\bigr)\ge0 .
\]
For $1/3\le\delta\le1$, use the second bounds. The difference is at least
\[
 135-39\delta-\frac{32(6+6\delta^2)}{(1+\delta)^2}
 =\frac{3(1-\delta)(13\delta^2+58\delta-19)}{(1+\delta)^2}\ge0 ,
\]
since the quadratic is positive at $1/3$ and increasing thereafter.
Both estimates are strict for $0<\delta<1$.

By Proposition~\ref{prop:admiss} and Lemma~\ref{lem:volume},
\[
 I(K)\ge 1-\frac{T}{140M}
 \ge 1-\frac{135-39\delta}{1120},
\]
as claimed. Equality requires $4\lambda^2 M=1$, since $T>0$.
At $\delta=0$ the axes are orthogonal, $M=8/27$, $T=5$.
At $\delta=1$ we have $M=1$ and equality requires $T=12$.
The bound $T\le6+2S$ then gives $S=3$, so the three axes coincide.
Both cases do give equality. The sign of the product coefficient can
be reversed by central reflection. The second case precludes any
increase of the slope in \eqref{eq:lin}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}]
A ball has ratio one. Otherwise \eqref{eq:lin} gives the bound, and
equality requires $\delta=0$ and the extremal coefficient in
\eqref{eq:ext}. Conversely this coefficient is admissible and gives
$I=1-(3\sqrt6/8)^2/7=197/224$.
\end{proof}

\begin{remark}
Equations \eqref{eq:vol} and \eqref{eq:key} imply the spherical
inequality $\max F\ge(14/9)\E F$, with equality precisely for an
orthogonal triple, i.e.\ a regular octahedron of six signed points.
Aulbach, Markham and Murao \cite[(20), \S VI.C]{AMM} identified the
octahedron numerically in a related optimisation over six points on a
sphere. For three antipodal pairs, the squared product of single-qubit
overlaps in their problem is $F(n)/64$, since each pair contributes
$(1+n\cdot a_j)(1-n\cdot a_j)/4$. The inequality above is restricted
to such pairs.
\end{remark}

\section{Inward displacement and a fixed denominator}\label{sec:end}

For fixed $a,b,c$ and $\lambda\ne0$, consider
\[
 h_w(u)=w+\lambda(a\cdot u)(b\cdot u)(c\cdot u).
\]
Replacing $w$ by $w-s$ moves each supporting plane inwards by distance
$s$. Rescaling Proposition~\ref{prop:admiss} gives the smallest
admissible half-width $w_*=2|\lambda|\sqrt M$. For $w>w_*$ all
great-circle curvature radii are positive, so the boundary is smooth
and strictly convex. Its point with normal $u$ is
$h_w(u)u+\nabla_{\Sph^2}h_w(u)$, which moves by $-su$.
At the endpoint we use the limiting convex body, without requiring
smoothness of its boundary. Its volume ratio is
\begin{equation}\label{eq:term}
 I_*=\lim_{w\downarrow w_*}\left(1-\frac{\lambda^2T}{35w^2}\right)
     =1-\frac{T}{140M}.
\end{equation}

\newpage
\begin{theorem}[Endpoint ratios]\label{thm:end}
For nonballs in $\convclass_3$ the exact ranges of $I_*$ are as follows.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lc@{}}
\toprule
Number of distinct disk axes & Attainable endpoint ratios\\
\midrule
One   & $\{32/35\}$\\[2pt]
Two   & $(32/35,\,33/35]$\\[2pt]
Three & $[197/224,\,53/56]$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent The largest endpoint ratio occurs precisely for three coplanar
axes whose pairwise acute angles are $\pi/3$.
\end{theorem}

\begin{proof}
For a repeated axis write the triple as $(a,a,c)$. A common normal
gives $M=1$. Writing $r=|a\cdot c|$ gives $T=8+4r^2$, so
$I_*=(33-r^2)/35$. This proves the first two rows.

For the upper bound on $I_*$, write the eigenvalues of the Gram
matrix $G$ as $1-2d,1+d+e,1+d-e$, with the first the smallest.
They sum to three, so $0\le d\le1/2$. From
$\operatorname{tr}(G^2)=3+2S$ and $\det G=1-S+2p$ we obtain
\[
 S=3d^2+e^2,\qquad p=-d(d^2-e^2),\qquad
 T=5+9d^2+2d^3+(3-2d)e^2 .
\]
The matrix with rows $a,b,c$ has squared singular values equal to
these eigenvalues. Thus $\sum_j(a_j\cdot n)^2\ge1-2d$ for every unit
$n$. The arithmetic--geometric mean inequality gives
$M\le [2(1+d)/3]^3$. Now
\[
 9T-20(1+d)^3=(1-2d)(5-d)^2+9(3-2d)e^2\ \ge\ 0 .
\]
It follows that $T\ge(15/2)M$, so \eqref{eq:term} yields
$I_*\le53/56$.

Equality requires $d=1/2$ and $e=0$. Then
$G=\frac32(\mathrm{Id}-vv^{\mathsf T})$ for some unit $v$.
Its diagonal entries force $v_i^2=1/3$. Reversing axes as needed makes
all off-diagonal entries $-1/2$. Conversely this planar triple has
$M=1$, $T=15/2$ and attains the upper bound.

The minimum follows from Theorem~\ref{thm:min}. To see that every
intermediate value occurs with three distinct axes, let $G_s$ have
diagonal entries $1$ and off-diagonal entries $-s/2$, $0\le s\le1$.
Its eigenvalues are $1-s,1+s/2,1+s/2$. The rows of its positive
semidefinite square root give a continuous path of unit triples
with no parallel pair. The maximum $M$ depends continuously on the
triple by compactness of $\Sph^2$. Thus $I_*$ varies continuously
between the two endpoints.
\end{proof}

\subsection*{The tetrahedral example}
The initial support function in \cite[\S4.2]{GK}, with
$t=(1-R^2)/(1+R^2)$, is a constant plus a linear combination of $t$
and $t^3$. Write $t=v\cdot u$ for its polar axis $v$. In coordinates
where the vertices of a regular tetrahedron are the four points of
$\{\pm1\}^3$ with positive coordinate product, the tetrahedral rotations
include all changes of two signs. Averaging as in \cite[\S4.3]{GK}
kills the linear term and sends $t^3$ to
$6v_1v_2v_3u_1u_2u_3$. Thus every nonconstant average of this form
reaches \eqref{eq:ext} up to similarity at its endpoint.
This gives the exact value $197/224=0.8794642857\ldots$ for the
example behind the numerical calculation.

\begin{corollary}[Fixed rational denominator]\label{cor:gk}
Among constant-width bodies with reduced stereographic support
function
\[
 h=\frac{N(\zeta,\bar\zeta)}{(1+\zeta\bar\zeta)^3},
 \qquad \deg_\zeta N,\ \deg_{\bar\zeta}N\le3 ,
\]
the endpoint ratios fill $[197/224,53/56]$. In particular, the
numerator-independence assertion of Guilfoyle and Klingenberg
\cite[Conjecture 4.5]{GK} fails as stated.
\end{corollary}

\newpage
\begin{proof}
Put $D=1+\zeta\bar\zeta$ and use
\[
 u_1+\ii u_2=2\zeta/D,\qquad u_3=(1-\zeta\bar\zeta)/D .
\]
Each of $1/D,\zeta/D,\bar\zeta/D,\zeta\bar\zeta/D$ is affine in
$u$. For $0\le i,j\le3$ the monomial $\zeta^i\bar\zeta^j/D^3$
is a product of three such factors, pairing $\min(i,j)$ powers
first. Thus $h$ is a spherical polynomial of degree at most three.
Constant width makes its even part constant. The odd part is a sum
of linear and cubic terms, giving \eqref{eq:cubic} after multiplication
of the linear term by $\norm{u}^2$.

Conversely, every function in \eqref{eq:cubic} for $d=3$ has the
displayed rational form before reduction. The polynomial $D$ is
irreducible in the two independent variables $\zeta,\bar\zeta$.
Cancellation of a factor $D$ leaves bidegree at most $(2,2)$ over
$D^2$. The same reasoning then makes the odd part linear, which
gives a translated ball. A ball itself has denominator dividing $D$.
Hence the reduced-denominator condition selects exactly the nonballs
in $\convclass_3$. Theorem~\ref{thm:end} proves the claim.
\end{proof}

\subsection*{Two explicit examples} Start at half-width one with
\begin{equation}\label{eq:examples}
 h_1=1+\frac{u_3^3}{4},\qquad
 h_2=1+\frac{u_1^3-3u_1u_2^2}{16}.
\end{equation}
Their numerators over $D^3$ are respectively
$D^3+(1-\zeta\bar\zeta)^3/4$ and $D^3+(\zeta^3+\bar\zeta^3)/4$.
The cubic in the second formula factors as
$u_1(u_1-\sqrt3u_2)(u_1+\sqrt3u_2)$. On normalising the three
factors, both examples have $|\lambda|=1/4$ and $M=1$.
Both start smooth, move inwards by $1/2$, and end at width one.
Their endpoint ratios are respectively $32/35$ and $53/56$.
This comparison concerns the general rational conjecture. The
second body is not a body of revolution.

\subsection*{Use of generative AI}
OpenAI's ChatGPT (Codex, GPT-6, \href{https://chatgpt.com}{chatgpt.com})
was used on 16 December 2026 for literature searches, developing
the mathematical statements and proofs, checking calculations, and
generating the manuscript and the \LaTeX{} code for
Figure~\ref{fig:shadows}. The text is primarily AI-generated.
The figure is computed from \eqref{eq:amplitude}. The sources used for
the mathematical comparisons are listed below.

\end{document}